\documentclass[11pt,reqno]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amssymb,mathtools,booktabs,microtype}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{problem}{Problem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{observation}[theorem]{Observation}
\newtheorem{claim}[theorem]{Claim}
\newenvironment{claimproof}{\begin{proof}[Proof of the claim]}{\end{proof}}
\numberwithin{equation}{section}
\newcommand{\io}{\iota}
\newcommand{\eps}{\varepsilon}
\newcommand{\setm}{\setminus}

\title{Large interval subgraphs just above Mantel's bound}
\author[G. Wang]{Guoqing Wang}
\address{Guoqing Wang\\
School of Mathematical Sciences, Tiangong University\\
Tianjin 300387, P.R. China}
\email{gqwang1979@aliyun.com}
\author[J. Yue]{Jun Yue}
\address{Jun Yue\\
School of Mathematical Sciences, Tiangong University\\
Tianjin 300387, P.R. China}
\email{yuejun06@126.com}
\date{}

\begin{document}
\begin{abstract}
Erd\H{o}s, Gy\'arf\'as, Ordman and Zalcstein (\emph{Combinatorica}, 1989) asked for the supremum of all constants $c$ such that every sufficiently large $n$-vertex graph with at least $n^2/4+1$ edges contains an interval subgraph with more than $(1+c)n$ edges. In this paper, we show that this supremum is $1/2$. More precisely, every sufficiently large $n$-vertex graph with more than $n^2/4$ edges contains an interval subgraph with at least $\lfloor3n/2\rfloor-1$ edges; if the edge threshold is raised to $n^2/4+1$, the bound becomes $\lceil3n/2\rceil-1$. Both bounds are sharp. We also establish a stability theorem with an optimal coefficient of $3/2$.
\end{abstract}
\maketitle
\section{Introduction}
All graphs considered in this paper are finite and simple. An \emph{interval graph} is the intersection graph of a family of closed intervals on the real line. Every interval graph is chordal, that is, it has no induced cycle of length at least four. For a graph $G$, let $\io(G)$ denote the maximum number of edges in an interval subgraph of $G$, where the subgraph need not be induced. For integers $n\ge1$ and $0\le m\le\binom n2$, define
\[
 I(n,m)=\min\{\io(G): |V(G)|=n,\ e(G)\ge m\}.
\]
Since $\io(H)\le\io(G)$ whenever $H\subseteq G$, requiring $e(G)=m$ gives the same minimum.

At Mantel's bound, $I(n,\lfloor n^2/4\rfloor)=n-1$ for $n\ge2$. Since Mantel's theorem (the case $r=2$ of Theorem~\ref{turan}) guarantees a triangle as soon as one more edge is added, it is natural to ask how the extremal function changes at this threshold. In 1985, Erd\H{o}s and Laskar~\cite{EL} posed the analogous problem for chordal subgraphs. Erd\H{o}s, Gy\'arf\'as, Ordman and Zalcstein~\cite{EGOZ} proved that for even $n\ge4$ the sharp chordal bound at $m=n^2/4+1$ is $3n/2-1$. Gishboliner and Sudakov~\cite{GS} later determined the chordal extremal function exactly for $m\le\lfloor n^2/3\rfloor+1$ and asymptotically for all $m$.

Although upper bounds for chordal subgraphs apply equally to interval subgraphs, the corresponding lower bounds require a separate argument. For instance, the edges of $K_{2,2,2}$ incident with a fixed triangle form a chordal graph that is not an interval graph~\cite{EGOZ}. For $m\ge n^2/4+1$, Erd\H{o}s et al.\ proved that $I(n,m)\ge(1+c)n$ for some absolute constant $c>0$. Their even-order example gives $c\le1/2$. For further background, see Mahadev and Peled~\cite{MP}. The problem posed by Erd\H{o}s et al.\ can be formulated as follows.

\begin{problem}[Erd\H{o}s--Gy\'arf\'as--Ordman--Zalcstein {\cite{EGOZ}}]\label{egoz-problem}
Determine the supremum of all constants $c$ such that, for all sufficiently large $n$, every $n$-vertex graph with at least $n^2/4+1$ edges contains an interval subgraph with more than $(1+c)n$ edges.
\end{problem}
The conditions $e(G)>n^2/4$ and $e(G)\ge n^2/4+1$ are equivalent for even $n$, whereas for odd $n$ the latter requires one additional edge. Our first result determines $I(n,m)$ at both thresholds.

\begin{theorem}\label{main}
For all sufficiently large integers $n$,
\begin{align*}
 I(n,\lfloor n^2/4\rfloor+1)&=\lfloor 3n/2\rfloor-1,\\
 I(n,\lceil n^2/4\rceil+1)&=\lceil 3n/2\rceil-1.
\end{align*}
\end{theorem}
Theorem~\ref{main} answers Problem~\ref{egoz-problem}: the supremum is $1/2$, although it is not attained even if the strict inequality in the problem is relaxed. In particular, increasing the edge threshold from $\lfloor n^2/4\rfloor$ to $\lfloor n^2/4\rfloor+1$ increases $I(n,m)$ by exactly $\lfloor n/2\rfloor$ for all sufficiently large $n$. At both thresholds, the extremal functions for interval and chordal subgraphs coincide.

The extremal examples in Theorem~\ref{main} are obtained by adding at most two edges to a balanced complete bipartite graph. This bipartite structure also persists asymptotically for graphs satisfying the following stability conditions. For a cut $(A,B)$ of $G$, let $e(A,B)$ denote the number of crossing edges and write $e(A)=e(G[A])$.

\begin{theorem}\label{stab}
Let $(G_n)$ be a sequence of graphs with $|V(G_n)|=n$. Write $G=G_n$ and suppose that
\[
 e(G)\ge n^2/4-o(n^2)\qquad\text{and}\qquad \io(G)\le 3n/2+o(n).
\]
Then every maximum cut $(A,B)$ satisfies $|A|,|B|=n/2+o(n)$ and
\[
 e(A)+e(B)+|A||B|-e(A,B)=o(n^2).
\]
In particular, $G$ differs from a balanced complete bipartite graph in $o(n^2)$ edges.
\end{theorem}
The coefficient $3/2$ in Theorem~\ref{stab} is best possible, even when $e(G)=n^2/4$.
\begin{proposition}\label{sharp}
For every $\eps>0$, there exists $\gamma>0$ such that, for all sufficiently large $n$ divisible by four, some $n$-vertex graph $G$ satisfies
\[
 e(G)=n^2/4,\qquad \io(G)\le(3/2+\eps)n,
\]
while every bipartite subgraph of $G$ has at most $e(G)-\gamma n^2$ edges.
\end{proposition}

The remainder of the paper is organized as follows. Section~\ref{prelim} collects preliminary results, establishes the upper bounds in Theorem~\ref{main} and proves Proposition~\ref{sharp}. Section~\ref{stability} proves the stability theorem, and Section~\ref{exact} completes the proof of Theorem~\ref{main}.

\section[Preliminaries and extremal constructions]{Preliminaries and extremal constructions}\label{prelim}

In this section, we collect the interval graph representations used throughout the paper, establish the upper bounds in Theorem~\ref{main} and prove Proposition~\ref{sharp}. The basic tool is the following clique-ordering characterization, in which a \emph{bag} is a clique that need not be maximal.

\begin{theorem}[{\cite{FG}}]\label{clique-order}
A graph $H$ is an interval graph if and only if there is an ordered list of bags $B_1,\ldots,B_t$ covering its vertices and edges such that, for each $v\in V(H)$, the indices $i$ with $v\in B_i$ form a consecutive set.
\end{theorem}

In particular, any list of cliques of $G$ satisfying this consecutiveness condition determines an interval subgraph of $G$ whose edges are exactly the pairs occurring together in a bag. Deleting entire bags preserves consecutiveness among the surviving occurrences, as does concatenating lists on disjoint vertex sets. Unused vertices may be added as isolates.

\begin{lemma}[{\cite{EGOZ}}]\label{edge-star}
Every interval graph is chordal. For any edge $xy$ of a graph $G$, the subgraph consisting of all edges of $G$ incident with $x$ or $y$ is an interval graph.
\end{lemma}

A \emph{book} (not necessarily an induced subgraph) with spine $xy$ and $\ell$ pages consists of the edge $xy$ and $\ell$ other vertices, each adjacent to both $x$ and $y$, with no edges between the pages. It has $2\ell+1$ edges and is an interval graph by Theorem~\ref{clique-order}, using the spine together with one page at a time. If $\ell=0$, use the single bag $\{x,y\}$.

A \emph{caterpillar} is a tree obtained from a path by attaching leaves to its vertices. Order its path edges as bags along the path, placing the leaf bags of each internal path vertex between its two incident path edges. Place those at the initial and terminal vertices before the first path edge and after the last path edge, respectively. If the path consists of a single vertex, list its leaf edges in any order, using a singleton bag if there are no edges. Adding a common neighbour to every bag represents the cone over the caterpillar. These lists satisfy Theorem~\ref{clique-order}.

We also recall Tur\'an's theorem.

\begin{theorem}[{\cite{Turan}}]\label{turan}
For an integer $r\ge2$, every $K_{r+1}$-free graph on $N$ vertices has at most $(1-1/r)N^2/2$ edges.
\end{theorem}

We first determine the extremal function at Mantel's bound. If $G$ has $n\ge2$ vertices and $m=e(G)\ge\lfloor n^2/4\rfloor$, then by the Cauchy--Schwarz inequality,
\[
 \frac1m\sum_{xy\in E(G)}(d(x)+d(y))
 =\frac1m\sum_{v\in V(G)}d(v)^2
 \ge\frac{4m}n>n-1,
\]
where the last inequality follows from $4m\ge n^2-1$. Hence some edge $xy$ satisfies $d(x)+d(y)\ge n$. By Lemma~\ref{edge-star}, the subgraph consisting of all edges incident with $x$ or $y$ is an interval graph with $d(x)+d(y)-1\ge n-1$ edges. The balanced complete bipartite graph gives the reverse bound, since a triangle-free chordal graph is a forest (a shortest cycle would be induced). Thus $I(n,\lfloor n^2/4\rfloor)=n-1$.

We next establish the upper bounds in Theorem~\ref{main}. Put $p=\lfloor n/2\rfloor$ and $\delta=n-2p$. For sufficiently large $n$, Theorem~\ref{main} is equivalent to the assertion that
\begin{equation}\label{target}
 I(n,p(n-p)+1+\sigma)=n+p-1+\sigma
 \qquad(\sigma\in\mathbb Z,\ 0\le\sigma\le\delta).
\end{equation}
The upper bound follows from the following special case of the extremal constructions for chordal subgraphs.

\begin{lemma}[{\cite{EGOZ,GS}}]\label{chordal-upper}
Let $n\ge5$, $p=\lfloor n/2\rfloor$, and $\sigma\in\{0,\ldots,n-2p\}$. Construct $G$ from $K_{p,n-p}$ by adding $1+\sigma$ edges with a common endpoint in the class of size $n-p$. Then every chordal subgraph of $G$ has at most $n+p-1+\sigma$ edges.
\end{lemma}

Here the added edges form the balanced complete bipartite graph on $2+\sigma$ vertices, so this is the cited construction with larger class of size $n-p$. The graph has $p(n-p)+1+\sigma$ edges. By Lemmas~\ref{edge-star} and~\ref{chordal-upper}, $\io(G)\le n+p-1+\sigma$. This proves the upper bound in \eqref{target}.

\begin{proof}[Proof of Proposition~\ref{sharp}]
Fix $\eta=\min\{\eps,1/4\}$ and let $n=4m$ be sufficiently large. Set $r=2\lfloor\eta n/2\rfloor$. Then $r$ is even, and for sufficiently large $n$,
\[
 \eta n/2\le \eta n-2\le r\le\eta n\le m.
\]
Partition the vertex set into three sets $A,B,Z$ of sizes $2m-r/2,2m-r/2,r$, respectively. Choose $A_1\subseteq A$ and $B_1\subseteq B$ of size $m$ each. Take all edges between $A$ and $B$ and join every vertex of $Z$ to every vertex of $A_1\cup B_1$. The resulting graph has
\[
 (2m-r/2)^2+2mr=n^2/4+r^2/4
\]
edges. Since $|A\setm A_1|=|B\setm B_1|=m-r/2\ge r/2$, we may delete exactly $r^2/4$ edges between these two sets. Denote the resulting graph by $G$. Thus $e(G)=n^2/4$.

Let $H$ be any spanning interval subgraph of $G$. Order its vertices by nondecreasing right endpoints of their intervals, breaking ties arbitrarily. The interval of every later neighbour of a vertex $v$ contains the right endpoint of the interval of $v$. Hence the later neighbours of $v$ form a clique in $H$. As $G$ is tripartite, each vertex has at most two later neighbours. Moreover, each vertex outside $A_1\cup B_1\cup Z$ lies in no triangle of $G$ and hence has at most one later neighbour. Counting each edge of $H$ at its earlier endpoint gives
\[
 e(H)\le n+|A_1|+|B_1|+|Z|=3n/2+r\le(3/2+\eps)n.
\]
Therefore $\io(G)\le(3/2+\eps)n$.

The sets $A_1,B_1,Z$ still induce a complete tripartite graph $K_{m,m,r}$ with $m^2r$ triangles. Each edge belongs to at most $m$ of these triangles because $r\le m$. Every bipartite subgraph of $G$ must omit at least one edge from each of the triangles, and hence at least
\[
 m^2r/m=mr=\frac n4r\ge\frac{\eta n^2}{8}
\]
edges in total. Taking $\gamma=\eta/8$ proves the assertion.
\end{proof}

\section{Stability}\label{stability}

In this section, we prove Theorem~\ref{stab}. We first establish a density lemma concerning the proportions of vertices that belong to small cliques.

\begin{lemma}\label{density}
Let $(J_L)$ be a sequence of graphs with $|V(J_L)|=L$, and write $J=J_L$. For $j=2,3,4$, let $P_j$ be the set of vertices of $J$ belonging to a copy of $K_j$, and put $a_j=|P_j|/L$. If
\[
 e(J)\ge L^2/4-o(L^2)\qquad\text{and}\qquad a_2+a_3+a_4\le3/2+o(1),
\]
then $J$ has $o(L^3)$ triangles as $L\to\infty$.
\end{lemma}

\begin{proof}
Give each vertex of $P_2$ weight $1/L$ and all other vertices weight zero. For a weight function $w$, write $f(w)=\sum_{uv\in E(J)}w(u)w(v)$ and $d_w(v)=\sum_{u\in N_J(v)}w(u)$. Initially $f(w)=e(J)/L^2$ and the total weight is $a_2$. We use a local weight-transfer argument in the spirit of Motzkin and Straus~\cite{MS}, with the additional restriction that all weights on $P_3$ remain fixed. If nonadjacent vertices $u,v\in P_2\setm P_3$ have positive weights and $d_w(u)\ge d_w(v)$, transfer all the weight from $v$ to $u$. This changes $f(w)$ by $w(v)(d_w(u)-d_w(v))\ge0$. Each transfer preserves the total weight and reduces the number of vertices of positive weight outside $P_3$ by one. At termination those vertices form a clique of order at most two, since they belong to no triangle of $J$.

Write $x,y$ for their weights and $U,V$ for their respective neighbourhoods in $P_3$, using weight zero and the empty set for any absent vertex. Both $U$ and $V$ are independent, since neither supporting vertex belongs to a triangle. They are disjoint, since the two supporting vertices are adjacent when both are present. Set $Z=P_3\setm(U\cup V)$ and write $u=|U|/L$, $v=|V|/L$ and $z=|Z|/L$. The contribution to $f(w)$ from edges within $P_3$ meeting $Z$ is at most
\[
 \frac{|Z|(|P_3|-|Z|)+\binom{|Z|}{2}}{L^2}
 \le z(a_3-z/2).
\]
The remaining edges contribute at most $xy+xu+yv+uv=(x+v)(y+u)$. Since $x+y+u+v=a_2-z$, the arithmetic--geometric mean inequality gives
\begin{equation}\label{densityeq}
\begin{aligned}
 e(J)/L^2\le f(w)
 &\le (x+v)(y+u)+z(a_3-z/2)\\
 &\le (a_2-z)^2/4+z(a_3-z/2)\\
 &=a_2^2/4+z(a_3-a_2/2)-z^2/4.
\end{aligned}
\end{equation}

Pass to an arbitrary subsequence along which $a_2,a_3,a_4,z$ converge, and use the same symbols for their limits. Then $0\le a_2\le1$ and $a_2+a_3+a_4\le3/2$. By the edge density assumption and \eqref{densityeq}, maximizing the quadratic in $z$ over $z\ge0$ gives
\[
 1\le a_2^2+4\max\{a_3-a_2/2,0\}^2
 \le a_2^2+9(1-a_2)^2.
\]
Indeed, the last inequality follows from $a_3-a_2/2\le3(1-a_2)/2$. If $a_2<1$, then $(5a_2-4)(a_2-1)\ge0$ implies $a_2\le4/5$. The first inequality also yields
\[
 a_3-a_2/2\ge\sqrt{1-a_2^2}/2\ge3/10,
 \qquad a_2+a_4\le6/5-a_2/2.
\]

To rule out $a_2<1$, we use the restriction on vertices contained in copies of $K_4$. Every edge of $J$ has both endpoints in $P_2$, and $J[P_2\setm P_4]$ is $K_4$-free. By Theorem~\ref{turan} with $r=3$, the number of edges within $P_2\setm P_4$ is at most $(|P_2|-|P_4|)^2/3$, while the number of edges meeting $P_4$ is at most $|P_4|(|P_2|-|P_4|)+\binom{|P_4|}{2}$. Dividing by $L^2$ and passing to the limit, we obtain
\[
 \frac14\le \frac{(a_2-a_4)^2}{3}+a_4(a_2-a_4/2)
 \le\frac{a_2(a_2+a_4)}3
 \le \frac{a_2(6/5-a_2/2)}3
 \le\frac{16}{75}.
\]
The last inequality uses $0\le a_2\le4/5$ and the fact that $t(6/5-t/2)$ is increasing on $[0,4/5]$. This is a contradiction.

It follows that $a_2=1$ and $a_3\le1/2$ on the chosen convergent subsequence. Substituting these bounds into \eqref{densityeq} gives $1/4\le1/4-z^2/4$, so $z=0$. As this holds on every convergent subsequence of the bounded tuple $(a_2,a_3,a_4,z)$, we have $|Z|=o(L)$. Every triangle of $J$ lies in $P_3$ and intersects $Z$, because $U$ and $V$ are disjoint independent sets. Hence $J$ contains at most $|Z|\binom L2=o(L^3)$ triangles.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{stab}]
All asymptotic estimates in this proof are taken as $n\to\infty$. For each $v\in V(G)$, let $r(v)$ be the largest $j\in\{2,3,4\}$ for which $v$ belongs to at least $n^{j-1-1/10}$ copies of $K_j$, and set $r(v)=1$ if no such $j$ exists. We first show that
\begin{equation}\label{reserve}
 \sum_{v\in V(G)}(r(v)-1)\le\io(G)+o(n).
\end{equation}
For each $j=2,3,4$, independently choose $\lceil n^{3/10}\rceil$ uniformly random $(j-1)$-subsets of $V(G)$. For any fixed two of the independently chosen sets, the probability that they meet is $O(1/n)$, since each has size at most three. There are $O(n^{6/10})$ pairs, so the union bound makes the probability of any intersection $O(n^{-4/10})=o(1)$. If $r(v)=j\ge2$, each choice of size $j-1$ completes $v$ to a $K_j$ with probability at least
\[
 \frac{n^{j-1-1/10}}{\binom{n}{j-1}}\ge n^{-1/10}.
\]
The probability of no completing set of this size is at most $\exp(-n^{1/5})$. A union bound over vertices, together with the disjointness estimate, shows that with probability $1-o(1)$ the chosen sets are pairwise disjoint and every $v$ with $r(v)\ge2$ has a completing set of size $r(v)-1$.

Fix such a choice, discard the sets that are not cliques, and reserve the vertices of all remaining sets. There are $O(n^{3/10})=o(n)$ reserved vertices. Assign each unreserved vertex $v$ with $r(v)\ge2$ to a completing clique of size $r(v)-1$. For each chosen clique, list the bags obtained by adding one assigned vertex at a time to that clique. Lists associated with different cliques are vertex-disjoint, so their concatenation gives an interval subgraph of $G$ by Theorem~\ref{clique-order}. Each assigned vertex contributes at least $r(v)-1$ distinct edges to its chosen clique. Since each reserved vertex contributes at most three to the sum in \eqref{reserve}, the resulting interval subgraph has at least $\sum_v(r(v)-1)-o(n)$ edges, proving \eqref{reserve}.

Next choose a uniformly random $L$-subset of $V(G)$, where $L=\lfloor n^{1/100}\rfloor$, and let $J$ be the induced graph. For $j=2,3,4$, call a pair $(v,K)$ exceptional if $K$ is a copy of $K_j$ in $G$, $v\in V(K)$ and $r(v)<j$. There are at most $n^{j-1/10}$ such pairs for each $j$. The probability that all vertices of a given $K$ occur in the sample is $\binom L j/\binom n j\le(L/n)^j$. The expected number of exceptional pairs of order $j$ contained in $J$ is therefore at most
\[
 n^{j-1/10}(L/n)^j\le n^{-1/10+j/100}\le n^{-6/100}=o(1).
\]
By Markov's inequality and the union bound over $j=2,3,4$, with probability $1-o(1)$ there is no exceptional pair in $J$. On this event a vertex $v$ of $J$ can belong only to cliques of orders at most $r(v)$ among the orders $2,3,4$.

With probability $1-o(1)$, the sample also preserves, up to an $o(1)$ error, the mean of $r(v)-1$ and the edge and triangle densities of $G$. First draw $L$ vertices independently and uniformly with replacement. The three statistics are averages of bounded terms indexed by $j$-subsets of the draw positions, for $j=1,2,3$, respectively. In the clique statistics, terms with repeated vertices are zero. The population averages for edges and triangles are $e(G)/\binom n2$ and the number of triangles divided by $\binom n3$, respectively. The expectations differ from these population averages by at most $O(1/n)$, because for fixed $j\le3$ the probability of a repeated vertex among $j$ draws is $O(1/n)$. Terms with disjoint index sets are independent, and only $O(L^{2j-1})$ pairs of $j$-subsets intersect. Each variance is therefore $O(1/L)$. Chebyshev's inequality with tolerance $L^{-1/4}$ gives the desired concentration. Since repeated draws occur with probability $O(L^2/n)=o(1)$, conditioning on distinct draws preserves this conclusion and yields a uniform $L$-subset.

Choose a sample satisfying both the absence of exceptional pairs and the concentration conclusion. For $j=2,3,4$, let $P_j$ and $a_j$ refer to $J$ as in Lemma~\ref{density}. By \eqref{reserve} and the concentration of the sample mean,
\[
 a_2+a_3+a_4
 \le\frac1L\sum_{v\in V(J)}(r(v)-1)
 =\frac1n\sum_{v\in V(G)}(r(v)-1)+o(1)
 \le\frac{\io(G)}n+o(1)\le3/2+o(1).
\]
Since the edge densities differ by $o(1)$, we also have $e(J)\ge L^2/4-o(L^2)$. Lemma~\ref{density} implies that $J$ has $o(L^3)$ triangles. By concentration of the triangle density, $G$ has $o(n^3)$ triangles.

The absence of a positive density of triangles now yields the required structure of maximum cuts. Write the number of triangles of $G$ as $\lambda n^3$, where $\lambda=o(1)$. If $\lambda>0$, let $D$ consist of the vertices belonging to more than $\sqrt\lambda\,n^2$ triangles. Counting vertex--triangle incidences gives $|D|\le3\sqrt\lambda\,n=o(n)$. If $\lambda=0$, set $D=\varnothing$. Let $G'=G-D$ and $n'=|V(G')|$. Since at most $n|D|=o(n^2)$ edges are removed, $e(G')\ge n^2/4-o(n^2)$. Choose a vertex of maximum degree in $G'$ and let $S$ be its neighbourhood and $T=V(G')\setm S$. Every edge inside $S$ forms a triangle with the chosen vertex, so $e_{G'}(S)=o(n^2)$.

For every vertex of $T$, its degree in $G'$ is at most $|S|$. Summing these degrees yields
\[
 e_{G'}(S,T)+2e_{G'}(T)\le |S||T|.
\]
Consequently,
\[
 n^2/4-o(n^2)\le e(G')
 \le e_{G'}(S)+|S||T|-e_{G'}(T)\le n^2/4+o(n^2)-e_{G'}(T),
\]
where $|S||T|\le(n')^2/4\le n^2/4$. It follows that $e_{G'}(T)=o(n^2)$, $e_{G'}(S,T)\ge n^2/4-o(n^2)$ and $e(G')=n^2/4+o(n^2)$.

Restoring the vertices of $D$ changes the edge count by at most $n|D|=o(n^2)$, and extending $(S,T)$ to a cut of $G$ preserves all its crossing edges. Thus $e(G)=n^2/4+o(n^2)$ and every maximum cut $(A,B)$ satisfies
\[
 n^2/4-o(n^2)\le e(A,B)\le |A||B|=n^2/4-(|A|-|B|)^2/4.
\]
In particular, $|A|,|B|=n/2+o(n)$, and
\[
 |A||B|-e(A,B)=o(n^2),\qquad
 e(A)+e(B)=e(G)-e(A,B)=o(n^2).
\]
These two estimates give the desired bound. Completing the crossing edges and deleting the internal edges produces a complete bipartite graph after $o(n^2)$ edge changes. Moving at most $o(n)$ vertices between the classes balances them with at most $o(n^2)$ further edge changes.
\end{proof}

\section{Proof of Theorem~\ref{main}}\label{exact}
It remains to establish the lower bound in \eqref{target}. Suppose, to the contrary, that this bound fails for arbitrarily large $n$. Passing to a subsequence, fix $\delta$ and $\sigma$ and take an $n$-vertex graph $G$ with
\begin{equation}\label{bad}
 e(G)\ge p(n-p)+1+\sigma,\qquad \io(G)\le n+p-2+\sigma.
\end{equation}
Here $p=\lfloor n/2\rfloor$, $\delta=n-2p$ and $\sigma\in\{0,\ldots,\delta\}$, as in Section~\ref{prelim}. All asymptotic estimates are taken along this sequence or a further subsequence.

\subsection{The maximum cut}
Fix a maximum cut $(A_0,B_0)$. Call an edge within a side \emph{internal} and write $\Delta$ for the maximum internal degree. Each vertex has at least as many crossing neighbours as internal neighbours, since moving it cannot increase the cut. Let $m(x)$ count the nonneighbours of $x$ across the cut. By Theorem~\ref{stab},
\[
 |A_0|,|B_0|=n/2+o(n),\qquad \sum_xm(x)=o(n^2).
\]
Call a vertex \emph{typical} if $m(x)\le\eta n$, where $\eta=(n^{-2}\sum_xm(x))^{1/2}+n^{-1/2}$.
Then $\eta=o(1)$, and the number of vertices that are not typical is at most
\[
 \frac{\sum_x m(x)}{\eta n}\le\eta n=o(n).
\]
\begin{observation}\label{bookobs}
If $G$ contains a bounded number of vertex-disjoint books with $\ell$ pages in total, then
\begin{equation}\label{books}
 \io(G)\ge n+\ell-o(n).
\end{equation}
The same bound holds for two books sharing only a spine vertex.
\end{observation}

\begin{proof}
Reserve one typical vertex in each side outside the spines, omitting these two vertices from the books if necessary. This removes at most two pages. The remaining books occupy $\ell+O(1)$ vertices and contribute at least $2\ell-O(1)$ edges. On the vertices not used in the books, form two disjoint stars, one centred at each reserved vertex and with leaves in the opposite side, excluding the other centre. As each centre misses at most $\eta n=o(n)$ vertices across the cut, the stars contribute at least $n-\ell-o(n)$ edges. The books and stars are vertex-disjoint, so their bag lists concatenate to form an interval subgraph by Theorem~\ref{clique-order}. For two books sharing only a spine vertex, their bag lists can be placed consecutively, and the same count applies.

\end{proof}

Passing to a further subsequence, we may assume that either $\Delta\ge\alpha n$ for a fixed $\alpha>0$, or $\Delta=o(n)$. We treat these two cases separately.

\subsection{Linear internal degree}
Assume $\Delta\ge\alpha n$.
\begin{claim}\label{bigmiss}
There is a constant $\beta>0$ such that every internal edge $xy$ satisfies
\begin{equation}\label{heavy}
 m(x)+m(y)\ge\beta n.
\end{equation}
\end{claim}

\begin{claimproof}
Otherwise, along a subsequence we may take an edge $xy$ in $A_0$ with $m(x)+m(y)=o(n)$. Form a book on $xy$ with its $n/2-o(n)$ common neighbours in $B_0$. Let $v$ have internal degree $\Delta$.

If $v\in A_0$, then $v$ has at least $\Delta$ crossing neighbours. Choose a typical one $w$, omitting it from the first book if necessary. Among the $\Delta$ internal neighbours of $v$, all but at most $m(w)+2=o(n)$ are adjacent to $w$ and lie outside $\{x,y\}$. They are pages of a second book on $vw$. The two books are disjoint unless $v$ belongs to the first spine, when they share only $v$.

If $v\in B_0$, choose a typical internal neighbour $w$ of $v$ and omit $v,w$ from the first book. Again $v$ has at least $\Delta$ crossing neighbours, of which all but at most $m(w)+2=o(n)$ lie in $N(w)\cap(A_0\setm\{x,y\})$. These give pages for a disjoint book on $vw$. In both cases the total number of pages is at least $(1/2+\alpha)n-o(n)$, so Observation~\ref{bookobs} contradicts \eqref{bad}.

\end{claimproof}

Fix $0<\eps<\min\{\beta/2,1/100\}$. Write
\[
 X=\{x:m(x)\ge\eps n\},\quad k=|X|,\quad A=A_0\setm X,\quad B=B_0\setm X.
\]
By \eqref{heavy}, $A,B$ are independent. Moreover, $k=o(n)$ by the bound on $\sum_xm(x)$, and $k\ge1$ because $\Delta>0$. Let $h=|A||B|-e(A,B)$. Since these missing edges also cross the original cut, $h=o(n^2)$. For $u\in X$ put
\[
 S_u=N(u)\cap A,\qquad T_u=N(u)\cap B,\qquad D_u=|S_u|+|T_u|.
\]
Choose $v\in X$ maximizing $D_u$, and set $S=S_v$, $T=T_v$, $D=D_v$ and $H=\sum_{u\in X}(D-D_u)$.

Since $A,B$ are independent, $e(A,B)\le (n-k)^2/4-h$, $\sum_{u\in X}D_u=kD-H$, and $e(G[X])\le\binom k2$, we have
\[
 n^2/4-\delta/4+1+\sigma\le e(G)\le(n-k)^2/4-h+kD-H+\binom k2.
\]
It follows that
\begin{equation}\label{slack}
\begin{aligned}
 D+k&\ge n/2+k/4+1/2+\frac{1+\sigma-\delta/4+h+H}{k}\\
 &\ge p+1+\sigma+\frac{k}{10}+\frac{h+H}{k}.
\end{aligned}
\end{equation}
Indeed, subtracting $p+1+\sigma+(h+H)/k$ from the first lower bound in \eqref{slack} gives $k/4-1/2+1/k$, $k/4+3/(4k)$ or $k/4-1+7/(4k)$ for $(\delta,\sigma)=(0,0),(1,0),(1,1)$, respectively. After subtracting $k/10$ and multiplying by $20k$, the three expressions become $3k^2-10k+20$, $3k^2+15$ and $3k^2-20k+35$, respectively. All three are positive.

Call $u\in X$ active if $D_u\ge n/2-\eps n/2$. In particular, $v$ is active by \eqref{slack}. Every active vertex has at least $\eps n/3$ neighbours in each of $A,B$ for sufficiently large $n$. Indeed, its number of neighbours on the opposite side outside $X$ is at most $n/2-\eps n+o(n)$, so it has at least $\eps n/2-o(n)$ neighbours on its own side outside $X$. The maximum cut property gives at least as many crossing as internal neighbours in $G$, and deleting $X$ removes at most $k=o(n)$ of them.

Construct two consecutive books whose spines share $v$. Choose $a\in S$ and distinct $b,b'\in T$ with $ab,ab'\in E(G)$. Such a choice exists since $|S|,|T|=\Omega(n)$ and $h=o(n^2)$. In the following table, read the rows from top to bottom, forming each bag from the fixed set and one vertex at a time from the second column.
\begin{center}
\begin{tabular}{lll}\toprule
Fixed set&Vertices to add&Order\\\midrule
$\{b\}$&$A\setm S$&arbitrary\\
$\{v,b\}$&$S$&$a$ last\\
$\{v,a\}$&$T\setm\{b\}$&$b'$ last\\
$\{a,b'\}$&$X\setm\{v\}$&arbitrary\\
$\{a\}$&$B\setm T$&arbitrary\\\bottomrule
\end{tabular}
\end{center}
The vertex $b$ occurs throughout the first two rows and $v$ throughout the second and third. The occurrences of $a$ start at the last bag of the second row and continue to the end. Those of $b'$ start at the last bag of the third row and continue through the fourth. Every other vertex occurs once. The proposed ordering thus satisfies the consecutiveness condition in Theorem~\ref{clique-order}.

Delete all proposed bags that are not cliques in $G$; by Theorem~\ref{clique-order}, the surviving list represents an interval subgraph. The bags $\{v,b,a\}$ and $\{v,a,b'\}$ remain, so every fixed pair survives and each deletion costs at most two edges.

The first two rows contribute $|A\setm S|+1+2|S|$ distinct pairs. The third contributes $2(|T|-1)$ additional pairs because its fixed pair $va$ already occurs at the end of the second row. The fourth and fifth contribute $2(k-1)$ and $|B\setm T|$ pairs, respectively. Thus the reference edge count before the deletions is
\begin{equation}\label{list}
 (n-k-D)+1+2|S|+2(|T|-1)+2(k-1)=n+D+k-3.
\end{equation}

\begin{claim}\label{near}
The neighbourhoods of the active vertices satisfy
\begin{equation}\label{uniform}
 \max_{u\text{ active}}\bigl(|S_u\setm S|+|T_u\setm T|\bigr)=o(n).
\end{equation}
\end{claim}

\begin{claimproof}
Suppose otherwise. Choose a maximizing vertex $u=u_n$ along a subsequence on which the maximum is at least $2\gamma n$ for some fixed $\gamma>0$. Interchanging the sides if necessary, we have $|R|\ge\gamma n$ for $R=S_u\setm S$. In particular $u\ne v$. Choose a typical $d\in T_u$. Choose a typical $a\in S$ and distinct typical $b,b'\in T\setm\{d\}$ adjacent to $a$. These choices exist since $|S|,|T|,|T_u|$ are linear and $a$ misses only $o(n)$ vertices across the cut.

Omit the fourth row, the bag in which $d$ is an added vertex (in the third or fifth row), and the first-row bags corresponding to the vertices in $R$. This removes at most $2(k-1)+2+|R|$ pairs from \eqref{list}. Every remaining bag that is not a clique uses a missing crossing edge incident with $a$ or $b$, so removing such bags costs at most $2(m(a)+m(b))=o(n)$ further pairs. The two boundary triangles remain, so Theorem~\ref{clique-order} still applies. The vertices $u,d$ and those of $R$ are unused in the resulting list, so we can append a disjoint book on $ud$ with pages $R\cap N(d)$. Since $R\subseteq N(u)$, this book contributes at least $2(|R|-m(d))+1$ edges. By \eqref{list} and \eqref{slack},
\[
 \io(G)\ge n+D+k-3+|R|-o(n)\ge3n/2+\gamma n-o(n),
\]
contrary to \eqref{bad}. This proves \eqref{uniform}.
\end{claimproof}

Choose the vertices in the table at random to estimate the expected number of lost edges. Choose $a$ uniformly in $S$ and independently choose $(b,b')$ uniformly among ordered pairs of distinct vertices of $T$, conditioning on $ab,ab'\in E(G)$. The conditioning event has probability at least $1-2h/(|S||T|)=1-o(1)$. Thus the conditional probability of any prescribed value of each of $a,b,b'$ is $O(1/n)$. Outside the fourth row, every missing pair in a proposed bag is a missing crossing edge incident with $a$ or $b$. For any missing edge $xy$ with $x\in A$, $y\in B$, the edge can cause a failure only if $a=x$ or $b=y$, an event of probability $O(1/n)$. Each such missing edge accounts for at most two failed bags, and each failed bag costs at most two edges. Linearity of expectation gives an expected loss $O(h/n)$.

To estimate the fourth-row loss, first note that $D\ge n/2-o(n)$. Each inactive vertex contributes at least $\eps n/3$ to $H$, so there are $O(H/n)$ inactive vertices.

Write $\rho_n n$ for the maximum in \eqref{uniform}. For an active vertex $u\ne v$, the fourth-row bag fails only if $a\notin S_u$ or $b'\notin T_u$. Using $|S\setm S_u|+|T\setm T_u|=D-D_u+|S_u\setm S|+|T_u\setm T|$, its failure probability is at most
\[
 \frac{C_0}{n}(|S\setm S_u|+|T\setm T_u|)
 \le C_0\bigl((D-D_u)/n+\rho_n\bigr)
\]
for a constant $C_0$ independent of $u$.

Summing the losses from all five rows, the total expected loss is $O((h+H)/n+k\rho_n)$. Since $(h+H)/n\le(k/n)(k+(h+H)/k)$ and $k\rho_n\le\rho_n(k+(h+H)/k)$, this is $o(k+(h+H)/k)$. There is a choice for which the loss is at most its expectation. By \eqref{list} and \eqref{slack},
\[
 \io(G)\ge n+p-2+\sigma+k/10+(h+H)/k-o\bigl(k+(h+H)/k\bigr)
 >n+p-2+\sigma.
\]
The strict inequality holds for sufficiently large $n$, since $k/10+(h+H)/k\ge(k+(h+H)/k)/10$ and $k\ge1$. This contradicts \eqref{bad}.

\subsection{Sublinear internal degree}
Suppose now that $\Delta=o(n)$. Set $\eps=1/100$ and define $X,k,A,B,h$ as before. We still have $k=o(n)$. At least $k\eps n/2$ missing crossing edges have an endpoint in $X$, while at most $k\Delta$ internal edges meet $X$. For sufficiently large $n$, $k\Delta\le k\eps n/2$. If no internal edge survived the deletion of $X$, then $e(G)\le|A_0||B_0|-k\eps n/2+k\Delta\le|A_0||B_0|$, contrary to \eqref{bad}.

If both $A$ and $B$ contain an edge, choose one edge from each side as the spines of two disjoint books. Excluding the four spine vertices, we have at least $n-4\eps n-o(n)$ pages in total, contradicting Observation~\ref{bookobs} and \eqref{bad}.  Relabelling the two sides if necessary, we may assume that $F=G[A]$ contains an edge and that $B$ is independent.

Moreover, $F$ is triangle-free. If $A$ contains a triangle, it has $\ell\ge n/2-3\eps n-o(n)$ common neighbours in $B$. Listing the triangle with one such neighbour at a time gives a subgraph with $3\ell+3$ edges. Using the two disjoint stars as in the proof of Observation~\ref{bookobs} on the unused vertices contributes at least $n-\ell-o(n)$ further edges, giving $\io(G)\ge n+2\ell-o(n)\ge2n-6\eps n-o(n)$, again contradicting \eqref{bad}.

Put $q=\max\{0,|A|-\lceil n/2\rceil\}$. If $q>0$, then $|A_0|\ge\lceil n/2\rceil+q$ and hence $|A_0||B_0|\le(\lceil n/2\rceil+q)(p-q)=p(n-p)-q(q+\delta)$. The same bound holds for $q=0$ by balance. The $h$ missing edges between $A$ and $B$ are distinct from those meeting $X$.
The internal edges meeting $X$ number at most $k\Delta$, and every other internal edge belongs to $F$. Hence
\[
 e(G)\le |A_0||B_0|-h-k\eps n/2+e(F)+k\Delta.
\]
Combining this inequality with \eqref{bad} gives
\begin{equation}\label{budget}
 e(F)\ge h+q(q+\delta)+1+\sigma+k(\eps n/2-\Delta).
\end{equation}

Let $M$ be a maximum matching of $F$ and put $\nu=|M|\ge1$. Every edge of $F$ meets the $2\nu$ endpoints of $M$, for otherwise we could enlarge $M$. Since $\eps n/2-\Delta\ge\eps n/4$ for large $n$, \eqref{budget} implies
\begin{equation}\label{small}
 e(F)\le2\nu\Delta=o(n\nu),\qquad h=o(n\nu),\qquad k=o(\nu).
\end{equation}

In fact, $\nu=o(n)$. Suppose otherwise and pass to a subsequence on which $\nu=\Omega(n)$. Since only $o(n)$ vertices are not typical and $M$ is a matching, choose $xy\in M$ with both ends typical. These have $n/2-o(n)$ common neighbours in $B$, so a typical one $b$ exists.

Take a book on $xy$ with all common neighbours in $B$, ending at $b$. Continue with bags formed by $b$ and the ends of each other matching edge whose endpoints are both adjacent to $b$. Add the remaining neighbours of $b$ in $A\setm\{x,y\}$ as single leaves at $b$. The book ends at the triangle $\{x,y,b\}$, and every subsequent bag contains $b$ but no other vertex of the book. Hence Theorem~\ref{clique-order} applies. The book contributes $n-o(n)$ edges, the new edges incident to $b$ contribute $n/2-o(n)$, and at least $\nu-1-m(b)=\nu-1-o(n)$ further matching edges remain. Thus $\io(G)\ge3n/2+\nu-o(n)$, contradicting \eqref{bad}.

We next enlarge the maximum matching to a caterpillar forest whose number of edges is controlled by $e(F)$ and $\nu$. The construction uses the following classical characterization of maximum matchings.

\begin{theorem}[{\cite{Berge}}]\label{berge}
A matching $M$ of a graph is maximum if and only if it has no augmenting path, that is, a path between two distinct unmatched vertices whose edges alternate between edges outside and inside $M$.
\end{theorem}

\begin{lemma}\label{forest}
Let $F$ be triangle-free and let $M$ be a maximum matching of size $\nu\ge1$. For each $xy\in M$ there is a spanning forest of caterpillars containing $M$ with $s$ edges, where
\begin{equation}\label{gain}
 \nu s-e(F)\ge\frac{\nu^2}{2}-\frac{(\nu+1)^2}{8}.
\end{equation}
Each nontrivial component consists of a path on two or four matched vertices with unmatched leaves attached. Every nonisolated unmatched vertex of $F$ is such a leaf. The edges can be listed as interval bags beginning with $xy$, using singleton bags for isolates.
\end{lemma}
\begin{proof}
Let $u$ count the nonisolated unmatched vertices of $F$. The unmatched vertices form an independent set, since $M$ is maximal, and each has at most one neighbour in any matched pair, since $F$ is triangle-free. Furthermore, at most one endpoint of a matched pair has unmatched neighbours. A common unmatched neighbour would give a triangle, and two distinct such neighbours would give an augmenting path of length three, contradicting Theorem~\ref{berge}.

Between any two matched pairs there are at most two edges, and two such edges must be disjoint, since a vertex adjacent to both ends of a matched edge would lie in a triangle. Form an auxiliary graph whose vertices are the $\nu$ matching edges, joining two of them if their endpoint sets are connected by two edges of $F$. Take a maximal matching of size $j$ in this auxiliary graph. Between any two of the remaining $\nu-2j$ pairs there is at most one edge of $F$. Hence
\[
 e(F)\le\nu+2\binom{\nu}{2}+u\nu-\binom{\nu-2j}{2}
 =\nu^2+u\nu-\binom{\nu-2j}{2}.
\]

Start with $M$. For each edge of the auxiliary matching join its two pairs by one of the two available edges of $F$. Since no pair is used twice, the resulting paths have two or four vertices. To specify the choice at $xy$, interchange $x,y$ if necessary so that $x$ has no unmatched neighbour. If $xy$ is paired with another edge, exactly one of the two available joining edges meets $y$. Choose that edge. Thus in either case $x$ is an endpoint of its path and $xy$ is the first edge when the path is traversed from $x$.

Attach each nonisolated unmatched vertex to one matched neighbour. No leaf is attached at $x$. Order the bags of the component containing $xy$ first, starting with $\{x,y\}$. At each subsequent path vertex, place all its leaf bags immediately after the incoming path edge and before the outgoing edge, if any. This keeps all occurrences of that vertex consecutive. For other paths use the same order, listing any leaves of the initial vertex before the first path edge. Append singleton bags for isolates. Theorem~\ref{clique-order} applies to the resulting list.

The forest has $s=\nu+u+j$ edges. Putting $w=\nu-2j$, we obtain
\[
 \nu s-e(F)\ge\nu j+\binom w2
 =\frac{\nu^2}{2}+\frac{w^2-(\nu+1)w}{2}
 \ge\frac{\nu^2}{2}-\frac{(\nu+1)^2}{8}.\qedhere
\]
\end{proof}

For $x\in A$ let $m_B(x)=|B\setm N(x)|$, so $\sum_{x\in A}m_B(x)=h$. Choose $xy\in M$ minimizing $m_B(x)+m_B(y)$. The sum of $m_B(x)+m_B(y)$ over $xy\in M$ is at most $h$, so
\[
 B^*=B\cap N(x)\cap N(y),\qquad
 U=|B\setm B^*|\le m_B(x)+m_B(y)\le h/\nu.
\]
Apply Lemma~\ref{forest} with this edge. The forest retains the following surplus after accounting for the $U$ unavailable pages and the possible excess $q$:
\begin{equation}\label{margin}
 s-U-q-\sigma\ge\nu/32.
\end{equation}
Indeed, by \eqref{gain}, \eqref{budget} and $\nu U\le h$,
\begin{align*}
 \nu(s-U-q-\sigma)
 &\ge\frac{\nu^2}{2}-\frac{(\nu+1)^2}{8}+1+\sigma-q(\nu-\delta-q)-\nu\sigma\\
 &\ge\frac{\nu^2}{2}-\frac{(\nu+1)^2}{8}+1+\sigma-\frac{(\nu-\delta)^2}{4}-\nu\sigma.
\end{align*}
Here $q(\nu-\delta-q)\le(\nu-\delta)^2/4$ by completing the square. For $(\delta,\sigma)=(0,0),(1,0),(1,1)$, respectively, subtracting $\nu^2/32$ from the last line and multiplying by $32$ gives
\[
 3\nu^2-8\nu+28,\qquad 3\nu^2+8\nu+20,\qquad 3(\nu-4)^2+4.
\]
All three are positive, proving \eqref{margin}.

To realise the surplus in \eqref{margin}, we join a book on $xy$, cones over the caterpillar forest and a star centred at an unmatched vertex $z$. The book and the first cone meet at a triangle $\{x,y,b\}$ with $b\in B^*$, while the first cone and the star share $z$. Let $\mathcal F$ be the forest supplied by Lemma~\ref{forest} and $W=A\setm V(M)$, where $V(M)$ denotes the set of matching endpoints. Choose $z$ uniformly from $W$, which has size $|A|-2\nu=n/2+o(n)$. If $z$ is a leaf of $\mathcal F$, delete its leaf edge, making it isolated in the forest. Choose $b$ uniformly among the vertices of $B$ adjacent to $z$ and to all matched vertices in the component of $xy$. There are at least $|B|-5\eps n$ choices since each required vertex misses fewer than $\eps n$ vertices of $B$. In particular $b\in B^*$.

For each other nontrivial component whose matched vertices are not all adjacent to $b$, choose a separate centre in $B$ adjacent to all its matched vertices. Make these choices successively in a fixed order, uniformly among eligible vertices, avoiding $b$ and all previous centres. There are at least $|B|-4\eps n-1-\nu$ choices at every step. Both lower bounds are at least $cn$ for an absolute constant $c>0$ and sufficiently large $n$, since $\eps=1/100$ and $\nu=o(n)$. Write $C$ for the set of separate centres. Assign all other components of the modified forest, including its isolates, to $b$.

With the centres fixed, concatenate the following three bag lists in order.
\begin{enumerate}
\item Take the book on $xy$ with pages $B^*\setm C$, ending with $\{x,y,b\}$.
\item Take the cone from $b$ over its assigned components, placing the component of $xy$ first and the isolate $z$ last. The list begins with $\{b,x,y\}$ by Lemma~\ref{forest} and ends with $\{b,z\}$.
\item Take the star with centre $z$ and leaves in $B\setm(B^*\cup C)$.
\end{enumerate}
Append the disjoint cones on the components with separate centres. In each cone omit any unmatched leaf or isolate not adjacent to its centre, retaining all matched vertices. In the final star omit unavailable edges. The first two lists meet precisely in the triangle on $x,y,b$, which occurs at their common boundary. The second and third share only $z$, and the first and third are disjoint. The separate centres were excluded from both the book and the star. Every matched vertex is retained, and the occurrences of every vertex are consecutive. Theorem~\ref{clique-order} therefore guarantees that the resulting subgraph is interval. Figure~\ref{fig:bags} illustrates the order of the bags.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.68cm,y=.54cm,font=\small]
\foreach \x/\txt in {0/{x,y,p_1},1/{x,y,p_2},2/{x,y,b},3/{b,y,w},4/{b,z},5/{z,s},6/{z,t},7.45/{c,d,e}} {
 \node at (\x,0) {$\{\txt\}$};
}
\draw[densely dashed,thin] (6.72,-3.1)--(6.72,1.6);
\foreach \a/\b/\t in {0/2/Book,2/4/Cone,4/6/Star,7.05/7.85/Cone}{
 \draw (\a,.55)--(\a,.85)--(\b,.85)--(\b,.55);
 \node[above] at ({(\a+\b)/2},.86) {\t};
}
\foreach \a/\b/\h/\v in {0/2/-1/x,0/3/-1.9/y,2/4/-2.8/b,4/6/-1/z}{
 \draw[line width=.9pt] (\a,\h)--(\b,\h) node[midway,fill=white,inner sep=1.5pt] {$\v$};
 \fill (\a,\h) circle (1.5pt) (\b,\h) circle (1.5pt);
}
\node[align=center,font=\footnotesize] at (7.45,-1.65) {Separate\\centre $c$};
\end{tikzpicture}
\caption{An example of the bag ordering. The book and the first cone meet at $\{x,y,b\}$, and the cone and the star meet at $z$. The bars indicate the consecutive occurrences of the repeated vertices.}\label{fig:bags}
\end{figure}

For the reference count, ignore the deletion of the leaf edge at $z$, the exclusion of $C$ from the book and star, and all omissions due to missing adjacencies. The cones account for $|A|+s$ edges, including $xy,bx,by$. The book adds two edges for each page of $B^*\setm\{b\}$, while the star adds one for each vertex of $B\setm B^*$. Counting the common triangle only once yields
\begin{equation}\label{count}
 |A|+s+2(|B|-U-1)+U=n-k+|B|-2+s-U.
\end{equation}
The actual construction may lose edges through the use of separate centres, the omission of unmatched vertices, unavailable star edges and the initial deletion of a leaf edge. We estimate these losses from \eqref{count} in turn. Let $u$ be the number of vertices of $W$ that are nonisolated in $F$.

Conditional on $z$, each prescribed value of $b$ has probability at most $1/(cn)$. Every component with a separate centre contains at least one matched vertex missed by $b$; these witnesses are distinct across components. Consequently
\[
 \mathbb E(|C|\mid z)\le\sum_{w\in V(M)}\Pr(bw\notin E(G)\mid z)
 \le\frac1{cn}\sum_{w\in V(M)}m_B(w)\le\frac{h}{cn}.
\]
A separate centre in $B^*$ costs two book edges, while a separate centre outside $B^*$ costs one star edge. Averaging over $z$ gives an expected loss of at most $2h/(cn)$.

Condition on $z$ and fix $w\in W\setm\{z\}$. The probability that $w$ is assigned to $b$ and is not adjacent to $b$ is at most $m_B(w)/(cn)$, since it is bounded by the probability that $b$ misses $w$. If the component of $w$ requires a separate centre, condition on $z,b$ and all choices preceding that centre. At most $m_B(w)$ of the at least $cn$ available choices miss $w$. Averaging over these histories and adding the two bounds shows that the probability of omitting $w$ given $z$ is at most $2m_B(w)/(cn)$. Each omission costs at most one cone edge and one forest leaf edge. Summing over $w\in W\setm\{z\}$ and then averaging over $z$ gives expected loss at most $4h/(cn)$, without an independence assumption on the centres.

Finally, the number of unavailable star edges is at most $m_B(z)$, whose expectation is at most $h/|W|$. By Lemma~\ref{forest}, the initial deletion of a leaf edge has expected cost $u/|W|$. Since $u\le e(F)$, the total expected loss is at most
\[
 \frac{6h}{cn}+\frac{h+u}{|W|}=o(\nu)
\]
by \eqref{small}. There is a choice with loss at most this bound.

For this choice, we have $|B|=n-k-|A|\ge p-q-k$, so equations \eqref{count}, \eqref{margin} and \eqref{small} yield
\begin{align*}
 \io(G)&\ge n-k+|B|-2+s-U-o(\nu)\\
 &\ge n+p-2+\sigma+(s-U-q-\sigma)-2k-o(\nu)\\
 &\ge n+p-2+\sigma+\nu/32-2k-o(\nu).
\end{align*}
Since $k=o(\nu)$, the combined error is at most $\nu/64$ for sufficiently large $n$, irrespective of whether $\nu$ tends to infinity. As $\nu\ge1$, it follows that $\io(G)\ge n+p-2+\sigma+\nu/64>n+p-2+\sigma$, contrary to \eqref{bad}. This completes the proof of Theorem~\ref{main}.\hfill$\square$

\section*{Declaration of generative AI and AI-assisted technologies}
During the preparation of this manuscript, the authors used a large language model
to assist with checking arguments, organizing the exposition and
editing the language. The authors are responsible for the mathematical
statements, proofs, references and final text.

\end{document}